\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\vp}{v_p}

\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\Li}{Li}
\newcommand{\KL}{\mathcal L}
\newcommand{\Bd}{\mathcal B}

\newcommand{\Cp}{\mathbb C_p}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={The banana integral, the trilogarithm and two Kubota–Leopoldt branches},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[The banana integral and the trilogarithm]{The banana integral, the trilogarithm and two Kubota--Leopoldt branches}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
We apply Möbius inversion to the quotient of the three-loop amplitude by its period in the Domb modular coordinate. The result is a linear combination of four trilogarithms. Its complex radial limit and its Coleman value after removal of the Euler factor at $p$ give $7\zeta(3)$ and $7L_p(3,\omega^{-2})$, respectively, with the same normalization. We derive a convergent expansion for finite sums of its coefficients. The even-order terms involve values on cyclotomic branches, while the odd-order terms incorporate the character of conductor three. A sum of reciprocal fourth powers nearly doubles the precision. We compute the quadratic term of the error and show that the loss of one digit at the prime five is exact.
\end{abstract}
\maketitle
\section{A finite formula}
Let $p\ge5$ be prime and let $\omega$ denote the Teichmüller character. For $q=p^s$, $s\ge1$, define
\[
 a_n=\mathbf 1_{2\nmid n}\big(1-9\mathbf 1_{3\mid n}\big),\qquad
 A_s=\sum_{\substack{1\le n<q\\p\nmid n}}\frac{a_n}{n^3},\qquad
 H_s=\sum_{\substack{1\le n<q/3\\p\nmid n}}\frac1{n^4}.
\]
The values of $a_n$ on the residue classes $1,2,3,4,5,0$ modulo six are $1,0,-8,0,1,0$. Let $\psi(n)=(\frac n3)$, $\chi=\psi(p)$, and $\epsilon_p=\mathbf1_{p=5}$.

\begin{thm}\label{finite}
For every $s\ge1$, modulo $p^{2s-\epsilon_p}$,
\[
 \boxed{\displaystyle
 L_p(3,\omega^{-2})\equiv A_s+\frac{q}{48}H_s
 \equiv A_s+\frac{27}{32}\chi^s q L_p(4,\psi\omega^{-3}).}
\]
\end{thm}
For example, for $p=7$ and $s=2$ we have $A_s\equiv1884\bmod2401$. Subtracting $5\cdot49$ gives $1639$, the value of the first branch modulo $2401$.

Theorem \ref{all} expands $A_s$ to all orders in $(\chi p)^s$. Theorem \ref{primitive} identifies the coefficients with values of primitives of the same germ. In particular, for the first correction the projected primitive has complex value $\frac{17}{16}L(4,\psi)$ and $p$-adic value $\frac{17}{16}L_p(4,\psi\omega^{-3})$ after omitting multiples of $p$.

\markbox{\textbf{Objects of comparison.} The common object is a power series germ with rational coefficients. On the complex side we evaluate its radial limit. On the $p$-adic side we continue its trilogarithms by Coleman integration and specify the limit at the singular point. Inversion and removal of the factor at $p$ are part of the construction.}

\section{From the Domb period to the common germ}
In the normalization of Bloch, Kerr, and Vanhove \cite{bkv} the three-loop integral with all masses equal to one is
\[
 I(T)=\int_{\mathbb R_{>0}^3}
 \frac{dx_1\,dx_2\,dx_3}{x_1x_2x_3\big((1+\sum x_i)(1+\sum x_i^{-1})-T\big)}.
\]
Set $D_0=1,D_1=4$, $W_0=0,W_1=1$. Both sequences satisfy
\[
 (n+1)^3Y_{n+1}=2(2n+1)(5n^2+5n+2)Y_n-64n^3Y_{n-1}
 \qquad(n\ge1).
\]
Let $G(x)=\sum D_n x^n$ and $W(x)=\sum W_n x^n$. The differential equation and the value at zero in \cite[\S\S{}2 and 7.2]{bkv} give the following identity of germs at zero,
\[
 I(64x)=7\zeta(3)G(x)-24W(x). \tag{1}
\]
Indeed, with $\theta=x\,d/dx$, the operator $\theta^3-2x(2\theta+1)(5\theta^2+5\theta+2)+64x^2(\theta+1)^3$ sends $G,W,I(64x)$ to $0,x,-24x$, respectively. The constant term determines the holomorphic solution. For the domain of integration and the change of coordinates in the Picard--Fuchs equation, see \cite{PG15}.

We use $Q=e^{2\pi i\tau}$ to distinguish the modular parameter from the height. Let $\eta_d=\eta(d\tau)$ and $E_4(Q)=1+240\sum_{n\ge1}\sigma_3(n)Q^n$. Write
\[
 \xi=-\left(\frac{\eta_2\eta_6}{\eta_1\eta_3}\right)^6,\qquad
 g=\frac{E_4(Q)-E_4(Q^2)-9E_4(Q^3)+9E_4(Q^6)}{240}.
\]
By \cite[Proposition 3.1]{shv}, with $g_n=[Q^n]g$,
\[
 E(Q):=\frac{I(64\xi(Q))/G(\xi(Q))-I(0)}{24}
 =-\frac{W(\xi(Q))}{G(\xi(Q))}
 =\sum_{n\ge1}\frac{g_n}{n^3}Q^n. \tag{2}
\]
Our $E$ has the opposite sign to that in \cite{shv}. We first use the local germ and then the series on the right-hand side for $|Q|<1$.

\begin{thm}\label{germ}
If $\mu$ is the Möbius function, then
\[
 \begin{aligned}
 F(Q)&=\sum_{r\ge1}\mu(r)E(Q^r)=\sum_{n\ge1}\frac{a_n}{n^3}Q^n\\
 &=\Li_3(Q)-\frac18\Li_3(Q^2)-\frac13\Li_3(Q^3)+\frac1{24}\Li_3(Q^6).
 \end{aligned}\tag{3}
\]
In particular, $12\lim_{Q\to1^-}F(Q)=I(0)$.
\end{thm}
\begin{proof}
The expansion of $g$ gives $g_n/n^3=\sum_{d\mid n}a_d/d^3$. Indeed, $\sigma_3(n)/n^3=\sum_{d\mid n}d^{-3}$ and each term with argument $Q^j$ selects the divisors that are multiples of $j$. Inversion proves (3). On each disc $|Q|\le r_0<1$ we have $E(Q^r)=O(r_0^r)$, so the inversion defines a holomorphic function there. Absolute convergence allows us to take the limit term by term.
\end{proof}

\section{The Mellin quotient and the finite part}
Proposition 3.2 of \cite{shv} gives the factorization
\[
 L(g,w)=\zeta(w-3)\,P(w),\qquad
 P(w)=(1-2^{-w})(1-3^{2-w})\zeta(w).
\]
The same convolution as in Theorem \ref{germ} verifies it, initially for $\Re w>4$. The Dirichlet series of $a_n$ is $P(w)$. At $w=3$ we have
\[
 P(3)=\tfrac7{12}\zeta(3),\qquad L(g,3)=-\tfrac7{24}\zeta(3).
\]
Both values have a direct interpretation on the disc. For $t>0$, inversion of (3) gives the Lambert series
\[
 E(e^{-t})=\sum_{n\ge1}\frac{a_n}{n^3}\frac1{e^{nt}-1},\qquad
 \lim_{t\to0^+}\left(E(e^{-t})-\frac{P(4)}t\right)=-\frac{P(3)}2 .
\]
Indeed, $(e^u-1)^{-1}-1/u$ is bounded for $u>0$ and tends to $-1/2$ at zero. Thus the finite part of $I(64\xi)/G(\xi)$, continued by (2) and expressed in the parameter $t=-\log Q$, is zero. The constant contribution from (1) cancels that of the Eichler integral.

\textbf{The factor at $p$.} Since $a_{pn}=a_n$, subtracting $p^{-3}E(e^{-pt})$ amounts to omitting terms whose summation index in the Lambert series is divisible by $p$. This multiplies the finite part by $1-p^{-3}$. For $F$ the same operation simply removes the indices divisible by $p$.

\textbf{Why separate $\zeta(w-3)$.} If $e$ is a positive odd integer, $L(g,-e)=0$ by the trivial zero of $\zeta(-e-3)$. Interpolating these values on a dense subset of a disc would give the zero function. Here we interpolate the algebraic values of $P(-e)$ with the Euler factor at $p$ removed. Starting from the coefficients of (3) yields the same Dirichlet series.

\textbf{The alternating twist.} To form the series with coefficients $(-1)^ng_n$, subtract twice the odd-index part from the original series. Removing the geometric factor with ratio $2^{3-w}$ gives this odd-index part, since $g_{2n}=8g_n$. The Mellin quotient becomes $(2^{4-w}-1)P(w)$, as in \cite[Eq.~28]{shv}. The factor equals one at $w=3$. On the weight disc its derivative retains additional information.

\section{The value at one by Coleman integration}
Fix a branch of the $p$-adic logarithm on $\Cp$. Denote by $\Li_3^{\rm Col}$ the Coleman trilogarithm for this branch, normalized by $\sum_{n\ge1}x^n/n^3$ on $|x|_p<1$. It is locally analytic on $\mathbb P^1(\Cp)\setminus\{1,\infty\}$. Let $F^{\rm Col}$ be the combination in (3) formed with these trilogarithms. On
\[
 \Omega_p=\mathbb P^1(\Cp)\setminus\big(\{\infty\}\cup\mu_{6p}\big),
 \qquad \mu_{6p}=\{Q:Q^{6p}=1\},
\]
define
\[
 F^{[p]}(Q)=F^{\rm Col}(Q)-p^{-3}F^{\rm Col}(Q^p).
\]
Its expansion on the open unit disc is $\sum_{p\nmid n}a_nQ^n/n^3$. By (2)--(3), the equality with the Möbius inversion makes sense there as an identity of series with rational coefficients.

\begin{thm}\label{col}
The Coleman limit of the function above satisfies
\[
 \boxed{12\lim_{Q\to1}'F^{[p]}(Q)=7L_p(3,\omega^{-2}).}\tag{4}
\]
It is independent of the branch of the logarithm.
\end{thm}
\begin{proof}
We use Coleman's calculation \cite[Ch.~VII]{col} with the explicit convention of \cite[Notation 2.12 and Example 2.19, Eq.~2.2]{fur}. The primed limit requires the same value along every sequence $Q_j\in\Omega_p$ tending to $1$ for which $\mathbb Q_p(Q_1,Q_2,\ldots)$ has finite ramification index over $\mathbb Q_p$. The total degree may be infinite. In particular, sequences in a fixed finite extension are admissible.

For $n>1$ the cited result gives
\[
 \lim_{x\to1}'\Li_n^{\rm Col}(x)=\frac{p^n}{p^n-1}L_p(n,\omega^{1-n}).
\]
Each sequence $Q_j^d$ or $Q_j^{pd}$ with $d=1,2,3,6$ remains in the same field and avoids one. We apply the formula eight times. The factor $1-p^{-3}$ cancels $p^3/(p^3-1)$ and the four coefficients sum to $7/12$.
\end{proof}
Both the domain and the restriction denoted by the prime on the limit matter. The disc $|Q|_p<1$ contains no sequence tending to one. We use the analytic continuations of the four trilogarithms. This proof requires no integration over the real octant at the place $p$. For an independent comparison with the syntomic image on the singular fibre, see \cite{PG20}.

\section{A measure and interpolation of the quotient}
For $z\in\Zp$ let $e=(p-1)z-3$, $K=e+1$. In what follows, for a unit $x$ the expression $x^e$ denotes $x^{-3}(x^{p-1})^z$. Write $u=2^e$, $v=3^e$. For $i\ge0$ let $\theta_i=1$ if $i$ is even and $\theta_i=\psi$ if it is odd. Set
\[
 \KL_{3+i}(z)=L_p\big(3+i-(p-1)z,\theta_i\omega^{-2-i}\big).
\]
We use Kubota--Leopoldt interpolation \cite{kl}. For a positive integer $z$ and $m=K-i>0$,
\[
 m\KL_{3+i}(z)=-(1-\theta_i(p)p^{m-1})B_{m,\theta_i}.\tag{5}
\]
Here $B_{m,1}=B_m$ is the ordinary Bernoulli number. If $m$ is odd, $B_{m,\psi}=2\cdot3^{m-1}B_m(1/3)$. The trivial branch has a simple pole at argument one with residue $1-p^{-1}$. At $m=0$ on the trivial branch, $m\KL_{3+i}$ tends to $p^{-1}-1$ because the argument of the function is $1-m$. Thus (5) remains valid with the regularized product and $B_0=1$.

\begin{lem}\label{measure}
On $\Zp$ let $\nu(a+p^d\Zp)=(-1)^{a-1}/2$ for $1\le a\le p^d$. Then
\[
 \int_{\Zp^\times} x^e\,d\nu(x)=(1-2u)\KL_3(z).
\]
Moreover, the coefficient of $z^h$ in the power series for $\KL_3$ has valuation at least $h-\vp(h!)$.
\end{lem}
\begin{proof}
Compatibility follows from the oddness of $p$. The moments on $\Zp$ have exponential generating function $e^t/(1+e^t)$ by geometric summation and passage to the limit coefficient by coefficient as $p^d\to0$. For a positive odd exponent $e$ the Bernoulli expansion gives the moment $(1-2^{e+1})\zeta(-e)$. Restriction to the units contributes $1-p^e$, since $\nu(pU)=\nu(U)$ on compact open sets. We conclude by (5) and density. The bound follows from $\log_p(x^{p-1})\in p\Zp$ in the exponential expansion. It is preserved under products and inversion of series with unit constant term. Here $1-2u$ at $z=0$ equals $3/4$.
\end{proof}

Thus the analytic function
\[
 \Bd_p(z)=12(1-u)(1-9v)\KL_3(z)
\]
interpolates $12(1-p^e)P(-e)$ at integers $z>0$. Its value at $z=0$ agrees with (4). The alternating twist of \S{}3 gives $\Bd_p^*=(16u-1)\Bd_p$ and, in particular,
\[
 (\Bd_p^*)'(0)-\Bd_p'(0)=2\log_p(2^{p-1})\Bd_p(0).
\]

\section{The full expansion in height}
Define the exponential polynomials and the unit
\[
 A_s(z)=\sum_{\substack{1\le n<q\\p\nmid n}}a_n n^e,\qquad
 B=1+\tfrac12(5u-18v+9uv)\equiv1\pmod p .
\]
This $B$ depends on the weight, whereas the numbers $B_m$ are fixed. Indeed, modulo $p$ we have $u\equiv1/8$, $v\equiv1/27$, and $5/8-18/27+9/(8\cdot27)=0$.

\begin{thm}\label{all}
Uniformly for $z\in\Zp$ we have
\[
 A_s(z)=B\KL_3(z)+\frac u2\sum_{i\ge1}
       \left(\frac q2\right)^i\binom ei\KL_{3+i}(z)
       \begin{cases}
       7-9v/3^i,& i\text{ even},\\
       9\chi^s,& i\text{ odd}.
       \end{cases}\tag{6}
\]
At a pole we use $\binom ei\KL_{3+i}=\binom e{i-1}(K-i)\KL_{3+i}/i$. The tail starting at $i=r\ge1$ has valuation at least $rs-\lfloor\log_p r\rfloor-1$.
\end{thm}
\begin{proof}
First suppose $z$ is a positive integer. For $c=1,2,3,6$ let $P_c$ be the sum of $n^{K-1}$ over $1\le n\le q/c$, $p\nmid n$. Then $A_s=P_1-uP_2-9vP_3+9uvP_6$. With $b_c(q)=1-\{q/c\}$ and $\{\cdot\}$ denoting the fractional part,
\[
 P_c=J_c(q)-p^{K-1}J_c(q/p),\qquad
 J_c(q)=\frac{B_K(q/c+b_c(q))-B_K}{K}.
\]
For the term of degree $i$ in $q$, put $m=K-i$. If $m$ is even, the values $B_m(b_c(q))$ in the prescribed order are $B_m$ times
\[
 1,\quad 2^{1-m}-1,\quad (3^{1-m}-1)/2,\quad
 (2^{1-m}-1)(3^{1-m}-1)/2.
\]
If $m$ is odd, they are $-\chi^s B_m(1/3)$ times $0,0,1,2^{1-m}+1$. The exception for $m=1,c=1$ cancels on subtracting multiples of $p$. The formulas follow from the reflection and distribution identities for Bernoulli polynomials. Thus the subtraction in $P_c$ introduces precisely the factor $1-\theta_i(p)p^{m-1}$.

Combining the four sums, the constant term, including the subtraction of $B_K$, gives $B\KL_3$. For $i>0$ the multiplier of $B_{m,\theta_i}$, before the Euler factor and $\binom Ki q^i/K$, is
\[
  \frac{u}{2^{i+1}}\begin{cases}9v/3^i-7,&i\text{ even},\\-9\chi^s,&i\text{ odd}.\end{cases}
\]
For $i=K$ it is convenient to retain the combination $\binom{e}{i-1}(K-i)\KL_{3+i}/i$ before specializing, since $K-i=0$ at this point. Substitution of (5) gives (6), with the term at $i=K$ regularized. For $i>K$ the factor $\binom e{i-1}$ vanishes.

By the von Staudt--Clausen theorem, $\vp(B_m)\ge-1$. The expansion of $B_m(1/3)$ gives the same bound since $p\ne3$. By (5) and density, $(K-i)\KL_{3+i}$ is continuous with valuation at least $-1$ throughout the disc. The term of index $i$ therefore has valuation at least $is-\vp(i)-1$. The function $is-\lfloor\log_p i\rfloor$ is nondecreasing. This proves the tail bound, uniform convergence, and the extension of the identity by density.
\end{proof}

\section{First-order correction and acceleration}
For $i=2$ we have $m\equiv-4\bmod(p-1)$ at integral weights. The only possible denominator in (5) occurs at $p=5$. For $i\ge3$ the tail bound suffices. It follows that
\[
 A_s(z)\equiv B\KL_3(z)+q\chi^s\,\frac94 u e\,\KL_4(z)
 \pmod {p^{2s-\epsilon_p}}.\tag{7}
\]
Consider also $H_s(z)=\sum_{1\le n<q/3,\ p\nmid n}n^{e-1}$. By the same Faulhaber formula, now with odd index $e$ and $c=3$,
\[
 H_s(z)\equiv\chi^s\frac{3}{2v}\KL_4(z)\pmod {p^{s-\epsilon_p}}.
\]
Indeed, for integral weights with $e>1$ we have $B_e=0$ and the constant term comes from $-\chi^s B_e(1/3)$. The linear term contains $B_{e-1}$ with $e-1\equiv-4\bmod(p-1)$. From degree two onwards the valuation is at least $2s-1$. Continuity gives the result even when $e=1$. Therefore
\[
 \boxed{ B\KL_3(z)\equiv A_s(z)-\tfrac32 q e u v\, H_s(z)
       \pmod {p^{2s-\epsilon_p}}.}\tag{8}
\]
At $z=0$ we have $B=1$ and $e=-3$. Equations (7) and (8) prove Theorem \ref{finite}.

\textbf{The quadratic term and precision at five.}
Write $L_3=\KL_3(0)$, $L_4=\KL_4(0)$, and $L_5=\KL_5(0)=L_p(5,\omega^{-4})$. Expansion to second order gives, modulo $p^{3s-1}$,
\begin{align*}
 A_s+\tfrac{27}{32}\chi^s qL_4-L_3
 &\equiv \tfrac{47}{72}q^2L_5,\\
 A_s+\tfrac{q}{48}H_s-L_3
 &\equiv \tfrac{289}{72}q^2L_5 .
\end{align*}
Indeed, the term of index two in (6) is $q^2\binom{-3}2(7-1/27)/64$ times $L_5$. The tail starting at index three has valuation at least $3s-1$. For $H_s(z)$ the linear contribution in the expansion of \S{}7 is
\[
 \frac q6(3^{2-e}-1)(1-p^{e-2})B_{e-1}
 =-\frac q6(9/v-1)(e-1)\KL_5(z)
\]
at integral weights with $e>1$. The tail starting at index two has valuation at least $2s-1$ by the same Bernoulli argument as in \S{}6. Passing by continuity to $z=0$ gives
\[
 H_s\equiv \tfrac{81}{2}\chi^s L_4+\tfrac{484}{3}qL_5
       \pmod{p^{2s-1}},
\]
which yields the second formula.

If $p=5$, we interpolate with $m=4z-4>0$ and integers $z$ tending to zero in $\Z_5$. By the von Staudt--Clausen theorem, $5B_m\equiv-1\bmod5$. Equation (5) gives $5L_5\equiv(-4)^{-1}\bmod5$. Both rational coefficients are units at five. Hence the two errors in Theorem \ref{finite} have valuation exactly $2s-1$ for every $s\ge1$. At $p=17$ the factor $289=17^2$ gives precision at least $\min(2s+2,3s-1)$ in the second formula, since $L_5$ is integral at this prime by (5) with $m\to-4$.
\begin{cor}\label{fast}
Let $\mathsf E$ denote the shift $s\mapsto s+1$. For $r\ge1$ we have
\[
 \left[\prod_{j=1}^r\frac{\mathsf E-(\chi p)^j}{1-(\chi p)^j}\right]
 \frac{A_s(z)}B\equiv\KL_3(z)
 \pmod {p^{(r+1)s+r(r+1)/2-\lfloor\log_p(r+1)\rfloor-1}}.
\]
\end{cor}
\begin{proof}
In (6) the dependence on $s$ of the term of index $i$ is through $(\chi p)^{is}$. The operator fixes the constant term and annihilates the first $r$ variable terms. It increases the valuation of the remaining terms by $1+\cdots+r$. We apply the bound in Theorem \ref{all}.
\end{proof}

\subsection{The second branch as a primitive of the same germ}
Each $L$ in (6) at $z=0$ is obtained from (3) by logarithmic integration and, in odd degrees, a projection of conductor three. Let $k=3+i$ and
\[
 F_i(Q)=\sum_{n\ge1}\frac{a_nQ^n}{n^k},\qquad
 \Pi_\psi f(Q)=\frac{f(\rho Q)-f(\rho^{-1}Q)}{\rho-\rho^{-1}},
\]
where $\rho$ is a primitive cube root of unity. We have $(Q\,d/dQ)^i F_i=F$, and $\Pi_\psi$ multiplies the coefficient of degree $n$ by $\psi(n)$. Let $J_i=F_i$ for even $i$ and $J_i=\Pi_\psi F_i$ for odd $i$. Define
\[
 C_k=\begin{cases}(1-2^{-k})(1-3^{2-k}),&i\text{ even},\\
 1+2^{-k},&i\text{ odd}.\end{cases}
\]
\begin{thm}\label{primitive}
On the complex and $p$-adic sides, respectively,
\[
 J_i(1)=C_k L(k,\theta_i),\qquad
 J_i^{[p]}(1)=C_k\KL_k(0).
\]
Here $J_i^{[p]}$ is obtained by omitting the terms with $p\mid n$ and then continuing analytically. If $i$ is even, we take the primed limit of \S{}4. If $i$ is odd, we obtain an ordinary analytic value at one.
\end{thm}
\begin{proof}
The complex identity follows by absolute convergence. For even $i$ apply the proof of Theorem \ref{col} to the combination
\[
 \Li_k(Q)-2^{-k}\Li_k(Q^2)-3^{2-k}\Li_k(Q^3)+2^{-k}3^{2-k}\Li_k(Q^6).
\]
For odd $i$ write $T(Q)=\sum_{p\nmid n}\psi(n)Q^n/n^k$. Since $\psi(2)=-1$, we have $J_i^{[p]}=T(Q)+2^{-k}T(Q^2)$. We give the details of the rigid analytic continuation following the method of \cite[Theorem 3.5 and Proposition 3.7]{fkmt}.

For $\xi=\rho,\rho^{-1}$ and $N=p^d$, $d\ge1$, let
\[
 T_{\xi,N}(Q)=\frac{\sum_{1\le a\le N,\ p\nmid a}(\xi Q)^a a^{-k}}{1-(\xi Q)^N}.
\]
Under the conditions $|Q|_p\le1$ and $|1-\xi Q|_p=1$, the denominator is a unit. The difference between the approximations at levels $d+1$ and $d$ has norm at most $p^{-d}$, since after taking a common denominator we compare $(a+jN)^{-k}$ and $a^{-k}$. Thus the limit is rigid analytic on this domain and on $|Q|_p<1$ equals $\sum_{p\nmid n}(\xi Q)^n n^{-k}$.

Take the difference of the limits for $\rho$ and $\rho^{-1}$ and divide by $\rho-\rho^{-1}$. This continues $T$. For $J_i^{[p]}$ it suffices to impose the same conditions on $Q$ and $Q^2$. The domain contains the entire disc $|Q-1|_p<1$, since $p\ne3$.

The value of $T$ at one is the moment of $x^{-k}$ over the units with respect to the measure
\[
 \lambda(a+N\Zp)=\frac{1}{\rho-\rho^{-1}}
 \left(\frac{\rho^a}{1-\rho^N}-\frac{\rho^{-a}}{1-\rho^{-N}}\right)
 =\frac{\psi(a)-\psi(a-N)}3,\qquad 1\le a\le N .
\]
Compatibility follows by geometric summation. We have $\lambda(pU)=\chi\lambda(U)$ and the exponential generating function of the moments over $\Zp$ is
\[
 \int_{\Zp}e^{tx}\,d\lambda(x)=\frac{e^t-e^{2t}}{1-e^{3t}}
 =-\sum_{h\ge0}\frac{B_{h+1,\psi}}{h+1}\frac{t^h}{h!}.
\]
The first equality follows by finite geometric summation and passage to the limit coefficient by coefficient. For a sufficiently large positive integer $z$, the exponent $h=(p-1)z-k$ gives, by restriction to units and (5), the moment $\KL_k(z)$. By density,
\[
 \int_{\Zp^\times} x^{-k}(x^{p-1})^z\,d\lambda(x)=\KL_k(z)
 \quad(z\in\Zp).
\]
Setting $z=0$ gives the value of $T(1)$ and proves the result.
\end{proof}

\textbf{The linear correction.} With $i=1$ we obtain
\[
 J_1(1)=\frac{17}{16}L(4,\psi),\qquad
 J_1^{[p]}(1)=\frac{17}{16}L_p(4,\psi\omega^{-3}).
\]
Consequently, for the first sum in Theorem \ref{finite},
\[
 \boxed{\displaystyle\lim_{s\to\infty}
 \frac{\KL_3(0)-A_s}{(\chi p)^s}
 =\frac{27}{32} L_p(4,\psi\omega^{-3})
 =\frac{27}{34} J_1^{[p]}(1).}
\]
Indeed, the error in the quotient has valuation at least $s-\epsilon_p$. At $p=17$ the equality is understood in $\mathbb Q_{17}$ without inverting $17$ in the residue field. Thus integrating once and projecting the series in (3) recovers the linear term of the approximation.

\section{Zeros on the weight disc}
The two approximations to the value have different normalizations. By (6),
\[
 \Bd_p(z)=\frac{12(1-u)(1-9v)}{B}\lim_{s\to\infty} A_s(z).
\]
At $z=0$ the outer factor is seven. We must retain this factor when studying zeros. Lemma \ref{measure} and interpolation at $z=1$ give
\[
 \KL_3(z)\equiv\KL_3(1)
 =-(1-p^{p-4})\frac{B_{p-3}}{p-3}\equiv\frac{B_{p-3}}3\pmod p.
\]

\begin{cor}
If $p\nmid B_{p-3}$, the function $\Bd_p$ is a unit at every weight except in the case $p=7$, where
\[
 v_7(\Bd_7(z))=1+v_7(z-1/2).
\]
If $p\mid B_{p-3}$ and $d_p=(\KL_3(1)-\KL_3(0))/p$ is a unit, there is a unique zero $z_*\in\Zp$ of $\Bd_p$. It is simple and satisfies
\[
 z_*\equiv-\frac{\KL_3(0)/p}{d_p}\pmod p,\qquad
 \vp(\Bd_p(z))=1+\vp(z-z_*).
\]
We take $\vp(0)=+\infty$.
\end{cor}
\begin{proof}
The factors $1-u$ and $1-9v$ reduce to $7/8$ and $2/3$. For $p=7$, $B_4=-1/30$ and $u=64^{z-1/2}$, since $8\in1+7\mathbb Z_7$. It suffices to use $v_7(\log_7 64)=1$. In the second case Lemma \ref{measure} implies that $\KL_3/p$ is a restricted power series with integral coefficients whose reduction is affine with slope $d_p$. Hensel's lemma gives the root. The same affine reduction shows that every divided difference of this normalized series is a unit.
\end{proof}

For the two Wolstenholme primes below, the last three columns are computed modulo $p$ using sums of integers.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$p$&$\KL_3(0)/p$&$d_p$&$z_*$\\
\midrule
$16843$&$6760$&$7064$&$5092$\\
$2124679$&$1312492$&$567435$&$1166713$\\
\bottomrule
\end{tabular}
\end{center}
For $p=16843$ the first six digits of the zero, in order of increasing powers of $p$, are
\[
 (5092,\ 4296,\ 3775,\ 5340,\ 4371,\ 11501).
\]
The value of $\KL_3$ at this integer vanishes modulo $p^7$ by both the alternating moment and Corollary \ref{fast}. These calculations concern the weight disc for a fixed prime. They do not imply the existence of infinitely many exceptional primes.

\section{What carries over to the recurrence}
For the Domb companion sequence of \S{}2 let
\[
 R_s=p^{3s}W_{p^s},\qquad \Delta_s=\frac{R_s-R_{s-1}}{p^{3s}} \quad (s\ge1).
\]
At height one we use row $\alpha$ of \cite{PG11}. At all heights Theorem 2 of the supplement \cite{xii} to \cite{PG12} gives, for this row,
\[
 \Delta_s\equiv-\frac1{12}\sum_{1\le j<p/2}j^{-3}\pmod p.
\]
On replacing $j^{-3}$ by $j^{p-4}$, Faulhaber's formula and $B_{p-3}(1/2)=(2^{4-p}-1)B_{p-3}$ give the sum $-2B_{p-3}$ modulo $p$. Hence
\[
 2\Delta_s\equiv\KL_3(0)\equiv A_s\pmod p
 \qquad(s\ge1).\tag{9}
\]
The second congruence follows from Theorem \ref{finite} even for $p=5$. Thus the normalized jump of the companion sequence and the coefficient sum of the common germ have the same first digit at every height.

\textbf{An experimental distinction.} These are the exact valuations of $2\Delta_s-\KL_3(0)$ at successive heights. Dashes indicate untested indices $p^s>4500$.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$p$&$s=1$&$2$&$3$&$4$&$5$\\
\midrule
5&1&4&3&3&3\\
7&3&3&3&3&--\\
11&2&3&3&--&--\\
13&2&4&5&--&--\\
17&2&3&--&--&--\\
19&2&3&--&--&--\\
\bottomrule
\end{tabular}
\end{center}
For example, $p=7,s=4$ rules out a direct extension of (9) modulo $p^s$ to all heights. Formula (6) does control every digit of $A_s$. The modular change of coordinate and multiplication by the period of \S{}2 take place before extraction of $W_{p^s}$. Möbius inversion acts on the coefficients of $E$ in the variable $Q$.

\markbox{\textbf{Scope.} The exact comparison across places concerns the germ (3), the Mellin quotient, and its local factors. Congruence (9) does not determine the limit of $\Delta_s$. The regulator of the singular fibre is studied by a different method in \cite{PG20}, and the cuspidal measure of \cite{PG16} belongs to a different modular form.}

\section{Reproducible certificates}
Run the file \texttt{certificados.py} with \texttt{python certificados.py} using Python 3.9 or later, with no external libraries. Checks using \texttt{assert} require the interpreter to run in normal mode. The file contains four checks of the formulas and two root calculations.

\textbf{Finite sums.} In 36 cases we compare (6) over $\mathbb Q$ with direct sums at positive integral weights. In 90 cases we check (8) against Lemma \ref{measure}, including at negative weights. For these cases we also verify the formula for $H_s(z)$ using the measure $\lambda$ of Theorem \ref{primitive}. Corollary \ref{fast} with $r=3$ and $s=1$ yields nine digits from four heights for every $p\ge5$. We compare them with the measure in 24 cases.

To do this without iterating over $p^s$ indices, write $n=b+pj$ with $1\le b<p$ and $0\le j<N=p^{s-1}$. Modulo $p^d$ it suffices to use
\[
 n^e\equiv\sum_{h=0}^{d-1}\binom eh p^h b^{e-h}j^h.
\]
We split the sum weighted by $a_{b+pj}$ into six residue classes of $j$. For the alternating measure take $s=d$ and $S_h=\sum_{0\le j<N}(-1)^j j^h$. Shifting $j$ by one and using the oddness of $N$ gives
\[
 S_0=1,\qquad 2S_h=N^h-\sum_{k<h}\binom hk S_k\quad(h>0).
\]
Evaluation on representatives modulo $p^d$ suffices by the congruence of $x^e$ on each unit class. For the roots we also check $\KL_3(0)$ against Theorem \ref{finite} modulo $p^2$ and use Hensel's lemma to lift the root for $16843$.

\textbf{Recurrence.} In the 19 cases of \S{}9 we compute $Y_n=(n!)^3W_n$ by the integral recurrence
\[
 Y_n=(2n-1)(10n(n-1)+4)Y_{n-1}-64(n-1)^6Y_{n-2}.
\]
To obtain $R_s$ modulo $p^d$ with $n=p^s$, retain $Y_n$ modulo $p^{d+3(\vp(n!)-s)}$ and first divide out the common power of $p$. We keep $d=9+3s$ digits in each difference. The final nine digits suffice since the resulting valuations are less than nine.

\textbf{Sources.} We draw on the literature for the Picard--Fuchs equation, the Eichler parametrization and its Mellin factorization, Coleman's calculation, and classical interpolation. We present the inversion, the height formulas, and the numerical comparison with explicit proofs or algorithms, without claiming priority.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935148}{10.5281/zenodo.25935148}. The archive README lists the scripts and gives the commands for reproducing the checks.


\begin{thebibliography}{99}
\bibitem{bkv}
S. Bloch, M. Kerr and P. Vanhove.
\emph{A Feynman integral via higher normal functions}.
Compositio Mathematica 151 (2015), 2329--2375.
\href{https://arxiv.org/abs/1406.2664}{arXiv:1406.2664}.

\bibitem{shv}
A. Shvets.
\emph{Eta-products, Eichler integrals, and the Domb Apéry limit}.
Version 2, 25 December 2026.
\href{https://arxiv.org/abs/2604.06239v2}{arXiv:2604.06239v2}.

\bibitem{col}
R. F. CoLemman.
\emph{Dilogarithms, regulators and $p$-adic $L$-functions}.
Inventiones Mathematicae 69 (1982), 171--208.

\bibitem{fur}
H. Furusho.
\emph{$p$-adic multiple zeta values I. $p$-adic multiple polylogarithms and the $p$-adic KZ equation}.
Inventiones Mathematicae 155 (2004), 253--286.
\href{https://arxiv.org/abs/math/0304085}{arXiv:math/0304085}.

\bibitem{kl}
T. Kubota and H.-W. Leopoldt.
\emph{Eine $p$-adische Theorie der Zetawerte. I. Einführung der $p$-adischen Dirichletschen $L$-Funktionen}.
J. Reine Angew. Math. 214/215 (1964), 328--339.
\href{https://doi.org/10.1515/crll.1964.214-215.328}{doi:10.1515/crll.1964.214-215.328}.

\bibitem{fkmt}
H. Furusho, Y. Komori, K. Matsumoto and H. Tsumura.
\emph{Fundamentals of $p$-adic multiple $L$-functions and evaluation of their special values}.
\href{https://arxiv.org/abs/1508.07185}{arXiv:1508.07185}.

\bibitem{xii}
\emph{Cubic descent in six third-order modular families}.
Supplement to \emph{Cubic descent and exceptional weights for the companion to Apéry's sequence}, Theorem 2 and \S\S{}8--9.
\bibitem{PG11} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Supercongruences for companion solutions of third-order equations}. Research manuscript PG11.

\bibitem{PG12} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Cubic descent and exceptional weights for the companion to Apéry's sequence}. Research manuscript PG12.

\bibitem{PG15} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{The banana integral and an inhomogeneous Calabi--Yau equation}. Research manuscript PG15.

\bibitem{PG16} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Inhomogeneous Picard--Fuchs equations and the arithmetic of the banana integral}. Research manuscript PG16.

\bibitem{PG20} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Syntomic regulators of the three-banana pencil on the singular fibre and its smoothings}. Research manuscript PG20.

\end{thebibliography}
\end{document}